\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.83in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Two Corrections and Sharp Bounds for Ramanujan's Exceptional Integers},pdfauthor={C. M. Hong},pdfstartview=FitH,pdfkeywords={Ramanujan, quadratic forms, three squares, exceptional integers, Lean}}
\newtheorem{theorem}{Theorem}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\E}{\mathcal E}
\newcommand{\Qn}{Q_n}
\title[Ramanujan's exceptional integers]{Two Corrections and Sharp Bounds for\\
Ramanujan's Exceptional Integers}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\ifdefined\CorrespondenceEmail
  \email{\CorrespondenceEmail}
\fi
\subjclass[2020]{Primary 11E20, 11E25. Secondary 01A60, 68V20}
\date{28 December 2026\quad\textnormal{DOI \href{https://doi.org/10.5281/zenodo.25728277}{10.5281/zenodo.25728277}}}
\keywords{Ramanujan, quaternary quadratic forms, exceptional integers, three squares, Lean}
\IfFileExists{Two_Corrections_and_Sharp_Bounds_for_Ramanujan's_Exceptional_Integers.zip}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{Two_Corrections_and_Sharp_Bounds_for_Ramanujan's_Exceptional_Integers.zip} >>} file {Two_Corrections_and_Sharp_Bounds_for_Ramanujan's_Exceptional_Integers.zip}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (Two_Corrections_and_Sharp_Bounds_for_Ramanujan's_Exceptional_Integers.zip) /UF (Two_Corrections_and_Sharp_Bounds_for_Ramanujan's_Exceptional_Integers.zip) /Desc (Lean sources, verification log and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(Two_Corrections_and_Sharp_Bounds_for_Ramanujan's_Exceptional_Integers.zip) \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{The accompanying ZIP is also embedded in this PDF.}%
}{\newcommand{\leanarchive}{The Lean archive accompanies this paper as a separate ZIP file.}}
\begin{document}
\begin{abstract}
Ramanujan classified the integers missed by $2(x^2+y^2+z^2)+nu^2$
for positive odd $n$. His proof gives the correct case split, but (8.1)
drops a factor of two and the summary in \S7(iv) reverses the exponent
conditions. In $9n<N<25n$ the printed list and the true exceptional set
are disjoint. They differ exactly when $n\ge13$. We correct both formulas
and sharpen Ramanujan's bound $N<25n$ to $N\le25n-24$. We determine the
optimal gap in each odd residue class modulo eight and characterize every
coefficient attaining it. All mathematical results are verified in Lean.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}

\section{The same offset gives two counterexamples}
Let $n$ be a positive odd integer. Call a positive integer $N$ exceptional if
\[
  Q_n(x,y,z,u)=2(x^2+y^2+z^2)+nu^2=N
\]
has no solution in integers. In \cite[\S7(iv), p.~19]{R}, Ramanujan gives the
exceptions in $9n<N<25n$ as
\begin{equation}\label{form}
 N=cn+4^\kappa(16\nu+14),\qquad
 c=\begin{cases}1&n\equiv1\pmod4,\\9&n\equiv3\pmod4,\end{cases}
\end{equation}
where $\nu$ is a nonnegative integer. He specifies $\kappa=2$ if
$n^2\equiv1\pmod{16}$ and $\kappa>2$ if $n^2\equiv9\pmod{16}$.
The conditions must be interchanged.

Take the offset $224=4^2\cdot14$. For $n=17$ the printed rule lists $241$,
although
\[
  241=2(6^2+2^2+2^2)+17\cdot3^2.
\]
For $n=13$ it omits $237$. Only $|u|=1,3$ are possible, leaving $112=4^2\cdot7$
and $60=4\cdot15$, respectively, as the required sums of three squares.
Neither is possible. Divisibility by four forces the three variables to be
even, and division by four repeatedly leaves $7$ modulo eight.

\begin{theorem}\label{main}
Let $n$ be positive and odd, and let $9n<N<25n$.
Then $N$ is exceptional if and only if
$N=cn+4^\kappa(16\nu+14)$ for integers $\nu\ge0$ and $\kappa$ as follows.
\begin{center}
\setlength{\tabcolsep}{13pt}
\begin{tabular}{lcccc}
\toprule
$n\bmod8$ & 1 & 3 & 5 & 7\\
\midrule
$c$ & 1 & 9 & 1 & 9\\
$\kappa$ & $>2$ & $2$ & $2$ & $>2$\\
\bottomrule
\end{tabular}
\end{center}
\noindent Every entry of the printed list in this interval is represented.
The printed and corrected lists differ if and only if $n\ge13$.
\end{theorem}

\subhead{Scope and prior work}
Ramanujan's conclusion that each $\Qn$ misses only finitely many integers
stands. Pall \cite[pp.~47, 56--57]{P} proved that the four forms left open
by Kloosterman represent all sufficiently large integers. For the general
criterion see Bochnak and Oh \cite[Theorem~1.1]{BO}.

\newpage
\section{When both choices fail}\label{sec:choices}
Write $\E=\{4^j(8r+7):j,r\in\mathbb Z_{\ge0}\}$. By the Gauss--Legendre
three-square theorem \cite[\S3, (3.11)]{R}, these are precisely the nonnegative
integers that are not sums of three squares. Their possible residues modulo
eight are $7,4,0$.

\begin{proof}[Proof of Theorem~\ref{main}]
For even $N\ge4n$, the choices $u=0,2$ leave $N/2$ and $N/2-2n$.
These cannot both lie in $\E$, since no two of the three residues differ
by $2$ or $6$ modulo eight.

For odd $N$ in the given interval, $|u|$ must equal $1$ or $3$. Thus $N$
is exceptional precisely when both
\[
 A=(N-n)/2,\qquad B=(N-9n)/2
\]
lie in $\E$. Since $A-B=4n$, one is $0$ and the other $4$ modulo eight.
Consequently $a=A/4$ and $b=B/4$ both lie in $\E$ and $a-b=n$.
The odd member is $7$ modulo eight. The even member is a multiple of four.
These observations give the complete table.
\begin{center}
\setlength{\tabcolsep}{10pt}\begin{tabular}{ccccc}
\toprule
$n\bmod8$ & $a\bmod8$ & $b\bmod8$ & $N-cn$ & $\kappa$\\
\midrule
1 & 0 & 7 & $8a$ & $>2$\\
3 & 7 & 4 & $8b$ & $2$\\
5 & 4 & 7 & $8a$ & $2$\\
7 & 7 & 0 & $8b$ & $>2$\\
\bottomrule
\end{tabular}
\end{center}
Indeed the even member is $4^{\kappa-1}(8\nu+7)$. Multiplication by eight
gives \eqref{form}. Conversely the corrected rule fixes this even member,
and $a-b=n$ forces the other to be $7$ modulo eight. Both are positive
by the interval condition. Hence both obstructions hold.

The exponent of two in $N-cn$ is $2\kappa+1$ since $16\nu+14$ is twice an odd number. The two lists therefore
have no common entry. To see when they differ it suffices to try $\kappa=2$,
which occurs in exactly one list. The available offsets are $224+256\nu$.
For $c=9$ the first fits precisely when $16n>224$. For $c=1$ the required
interval is $(8n,24n)$. It contains $224$ at $n=13$. For $n\ge17$ its
length is $16n>256$. The least integer congruent to $224$ modulo $256$
above $8n$ therefore lies in the interval. Since it is positive, it is
$224+256\nu$ with $\nu\ge0$. Below $13$ neither choice of $c$ permits
even the minimum offset.
\end{proof}

\subhead{The rest of the list}
For completeness the earlier cases of \cite[\S7]{R} are correct. An even
$N<4n$ allows only $u=0$, so the test is $N/2\in\E$. Odd $N<n$ are missed,
and for odd $n<N<9n$ the test is $(N-n)/2\in\E$ since $|u|=1$ is forced.
The endpoints $n,9n,25n$ are represented by setting $x=y=z=0$.

\subhead{The missing factor of two in (8.1)}
For $n\equiv1\pmod8$, \cite[(8.1), p.~20]{R} correctly obtains
$M=4^\kappa(8\nu+7)$ with $\kappa>2$. Since $N=n+2M$, the printed
$n+4^\kappa(8\nu+7)$ must be $n+4^\kappa(16\nu+14)$.
Every number in the former family is represented with $u=1$, since
$2\cdot4^{\kappa-1}(8\nu+7)$ has odd exponent of two.
For instance, at $n=25$ the printed rule lists
\[
 473=25+4^3\cdot7=2(12^2+8^2+4^2)+25.
\]
At $n=41$ it omits the exception $937=41+4^3\cdot14$.
The printed offsets have even exponent of two and the correct ones have
odd exponent, so the two families are disjoint.

The calculation of $M$ in (8.1) and the conclusions of (8.2) and (8.3)
already give the correct case split. The text does not establish how
the two discrepancies arose.

\subhead{The collected editions}
The 1927 edition \cite[pp.~176--178]{C} retains both discrepancies.
Its editors record Dickson's correction \cite{D} concerning $15$ and the form
$(1,2,5,5)$ \cite[p.~341]{C}. In his commentary on paper~20, Berndt
\cite[pp.~368--369]{B} discusses Dickson's proofs for ternary forms and
the work of Kloosterman and Pall on almost universality. Neither Pall
nor Berndt points out the reversal in \S7(iv) or the lost factor in (8.1). We have found no
earlier explicit correction and make no claim to priority.

\newpage
\linespread{0.97}\selectfont
\enlargethispage{10pt}
\section{Sharp bounds in the four residue classes}
\setlength{\abovedisplayskip}{4pt}
\setlength{\belowdisplayskip}{4pt}
\begin{theorem}\label{sharp}
Every exception satisfies $N\le25n-24$. For $n\ge5$ the sharp
bound is $N\le25n-g$. In this range $25n-g$ is exceptional exactly
when the third column holds, with $e\in\E$. The examples hold for all
integers $t\ge0$.
\begin{center}
\setlength{\tabcolsep}{10pt}
\begin{tabular}{cccl}
\toprule
$n\bmod8$ & $g$ & Equality criterion & Examples of $n$\\
\midrule
1 & 24  & $3(n-1)=16e$ & $128t+81$\\
3 & 80  & $n\equiv3\pmod{16},\ n\ge19$ & $16t+19$\\
5 & 24  & $n\equiv21\pmod{32}$ & $32t+21$\\
7 & 112 & $n-7=8e$ & $64t+63$\\
\bottomrule
\end{tabular}
\end{center}
\noindent The only positive odd coefficient for which the class bound fails is $n=3$.
\end{theorem}

\begin{proof}
An exception $N>9n$ is odd and both $u=1,3$ fail. By the necessity
argument in Section~\ref{sec:choices}, \eqref{form} holds with the corrected exponent even
without assuming $N<25n$.

Put $D=25n-N=(25-c)n-(N-cn)$. The offset $N-cn$ is $224+256\nu$
for $\kappa=2$ and ranges over $128e$, $e\in\E$, for $\kappa>2$.
Hence
\[
\begin{array}{c|cccc}
 n\bmod8 & 1 & 3 & 5 & 7\\ \hline
 D\bmod64 & 24 & 16 & 24 & 48\\
 D\bmod128 & \text{--} & 80 & \text{--} & 112
\end{array}
\]
If $D\le0$, taking $u=5$ leaves $-D/2\ge0$, congruent to $20,24$ or $8$
modulo $32$. Every element of $\E$ is odd, congruent to $28$ modulo $32$,
or divisible by $16$. So $-D/2\notin\E$, a contradiction.
Hence $D>0$. The least positive residues in the table give the four gaps.

For $N\le9n$ and $n\ge5$ we have $16n\ge g$. The earlier cases of
\S7 and Theorem~\ref{main} give no exceptions for $n=1$ and just $1,17$
for $n=3$. Both satisfy the uniform bound, but $25\cdot3-80=-5$.

For $n\ge5$ the target $25n-g$ lies in $(9n,25n)$ except at $n=7$,
when $9n$ is represented and $0\notin\E$. For residues $1,7$ substitution
in Theorem~\ref{main} gives $24(n-1)=128e$ and $16(n-7)=128e$, respectively.
For residues $3,5$ it gives $n=16\nu+19$ and $3n=32\nu+31$, respectively,
for an integer $\nu\ge0$. The latter equation forces $\nu=3t+1$ and
$n=32t+21$ with $t\ge0$. This proves the four tests.

The middle families exhaust their rows. The first and last use $e=24t+15$
and $8t+7$, respectively, omitting $n=321,833$ ($e=60,156$) and
$n=231,487$ ($e=28,60$).
\end{proof}

\smallskip\noindent{\small\textbf{Formal verification.}
Lean 4.37.1 verifies both corrections and both theorems, including all equality
criteria. The archive includes Traverso Gianini's three-square proof \cite{T},
the kernel replay log and the axiom audit. Only standard Lean axioms occur.
\leanarchive\par}

\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}
\begingroup
\setlength{\parskip}{0pt}

\endgroup
\end{document}